\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.19in,top=0.98in,bottom=1.00in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{124864}
\definecolor{copper}{HTML}{A84417}
\definecolor{edge}{HTML}{8499A3}
\usepackage[colorlinks=true,allcolors=ink,pdfdisplaydoctitle=true,
 pdftitle={Optimal Clifford emitter circuits for even square photonic cluster states},
 pdfauthor={Dylan Souvage},pdfsubject={Quantum information and combinatorics}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\F}{\mathbb F_2}
\newcommand{\CX}{\mathrm{CX}}
\newcommand{\CZ}{\mathrm{CZ}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\code}{\mathcal C}
\newcommand{\QA}{https://qarena.ai/b/emitter}
\newcommand{\pc}{https://github.com/OpenRSI-Foundation/physics-commons/issues}
\newcommand{\oldrepo}{https://github.com/dsouvage/qarena-emitter-grids-12-16}
\newcommand{\archive}{\oldrepo/tree/c934af9cc599fe2ef4ec32e2ef8a1b7965c044ea/proof/rectangles-reviewed}
\newcommand{\gridexample}{%
  \color{edge}\linethickness{0.5pt}%
  \multiput(8,5)(0,24){6}{\line(1,0){120}}%
  \multiput(8,5)(24,0){6}{\line(0,1){120}}%
  \color{ink}\linethickness{1.6pt}%
  \multiput(8,5)(24,0){6}{\multiput(0,0)(0,48){3}{\line(0,1){24}}}%
  \multiput(32,29)(24,0){4}{\multiput(0,0)(0,48){2}{\line(0,1){24}}}%
  \linethickness{4pt}%
  \multiput(8,17)(48,0){3}{\multiput(0,0)(0,48){3}{\line(1,0){24}}}%
  \multiput(32,41)(48,0){2}{\multiput(0,0)(0,48){2}{\line(1,0){24}}}%
  \color{copper}\linethickness{2.8pt}%
  \multiput(8,29)(120,0){2}{\multiput(0,0)(0,48){2}{\line(0,1){24}}}%
  \color{black}\multiput(8,5)(24,0){6}{\multiput(0,0)(0,24){6}{\circle*{4}}}%
}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Optimal Clifford emitter circuits for\\[4pt]
even square photonic cluster states\par}
\vspace{10pt}
{\large Dylan Souvage}\\[3pt]
School of Information, University of California, Berkeley\\[2pt]
\href{mailto:dsouvage@berkeley.edu}{dsouvage@berkeley.edu}\\[5pt]
{\small January 4, 2027}
\end{center}
\begin{abstract}
How often must emitters interact to generate an open $L\times L$
photonic cluster state? For every even $L\ge4$ we prove that the
minimum is $L^2/2-1$ two-emitter gates in the one-pass Clifford model.
The saving relative to half the number of photons is exactly one gate.
An alternating circuit attains this bound with $L$ live emitters,
also the minimum. We assume product stabilizer inputs and unrestricted
emitter connectivity. The bounds hold on every successful branch,
even for adaptive schedules. Too few cycles in a branch's tensor
network would force more independent low-weight stabilizers than the
grid admits. The computer-assisted step reduces a binary rank inequality
for all even squares to exact checks on sides $4,6,\dots,32$.
\end{abstract}

\section{The boundary question}

A quantum emitter can generate a chain of entangled photons by
interacting with each photon just once. One way to build a
two-dimensional cluster is to generate the rows in parallel and
link them by gates between emitters
\cite{economou}. For example, the six rows of a $6\times6$ cluster have
thirty vertical edges. An interaction placed between two consecutive
columns can supply two of those edges at once. An alternating choice of
pairs uses seventeen interactions. Could a different emission order,
extra emitters or measurements save another gate?

Write $G_L$ for the open grid on $\{0,\dots,L-1\}^2$, with edges at
Manhattan distance one. Its graph state is the unique common $+1$
eigenstate of
\[
 K_v=X_v\prod_{u\sim v}Z_u .
\]
Equivalently, its amplitude on $x\in\F^{L^2}$ is
$2^{-L^2/2}(-1)^{\sum_{uv\in E(G_L)}x_ux_v}$.
We count only entangling gates between distinct emitters. Each use costs
one, including gates executed in parallel. The number of available
emitters is unbounded.

\paragraph{Model.}
An emitter starts in a one-qubit stabilizer state independent of all
other systems. We allow single-emitter Clifford gates, destructive Pauli
measurements, fresh preparations and classical control. Any pair of
emitters can undergo $\CX$ or $\CZ$. Emission creates a fresh photon
in $\ket0$ and applies a $\CX$ from its emitter to it. Each target photon
is emitted once. Only single-photon Cliffords may act on it thereafter.
The protocol is finite. Earlier outcomes may determine the later
operations, including the order and labels of emissions. A successful
branch has nonzero probability and produces the exact labelled grid state
after its specified local corrections. All persistent quantum memory
other than the output photons counts as emitters.

\begin{theorem}\label{main}
For even $L\ge4$, every successful branch uses at least $L$ simultaneously
live emitters and at least
\[
                         g_L=\frac{L^2}{2}-1
\]
two-emitter gates. A single fixed schedule attains both bounds on every
branch, with only final Pauli corrections depending on the record.
\end{theorem}

Thus adding emitters cannot improve the gate count. Nor can accepting
only favorable outcomes reduce the number of gates on a successful run.
We make no assertion about the cost of an aborted run.
For the fixed schedules in the boundary question of Ma \cite{boundary},
the exact discrepancy is
\[
   \frac{L^2/2-g_L}{L}=\frac1L \longrightarrow 0
     \quad\text{as even }L\longrightarrow\infty.
\]
The restriction on side length matters. At $L=2$ a single emitter generates
a path $1,2,3,4$ using Hadamards between emissions and a final $X$
measurement with a Pauli correction. Local complementations at $2,3,2$
in that order give a four-cycle at no paid cost \cite{hein,archive}.

\paragraph{Earlier results.}
For a fixed photon order, Li, Economou and Barnes related the emitter
requirement to the largest prefix entanglement \cite{li}.
GraphiQ \cite{lin}, Takou, Barnes and Economou \cite{takou}, and
Revis et al.\ \cite{revis} study preparation algorithms and resource
optimization. A large cut rank forces memory, but by itself gives little
control over how often different memory qubits must interact.

Aurora's circuits in Table~\ref{records} use alternating crossings.
Qian \cite{qian} described the even-square construction in
Physics Commons problem PC-90522. Qian and Yu \cite{density} proved
$g_L\ge (L-2)^2/2-(4L-4)$, which settles the leading density.
Ma \cite{ma} obtained $15\le g_6\le17$ and $26\le g_8\le31$ by balanced
cuts and a weighted count of junctions. The boundary question asks for
the next order. An area bound with a linear error cannot distinguish
the loss of one gate from the loss of an entire row of gates.

The proof below develops the square case of the rectangular argument
in the author's December 2026 QArena archive \cite{archive}.
We give the reduction across sizes explicitly, supply direct arguments
for the short words and the ordinary trees, and prove a branchwise
version allowing adaptive choices and general two-qubit Cliffords.
The fixed-outcome network viewpoint follows the nine-photon proof in
Nilsson's project \cite{nilsson}. Table~\ref{records} distinguishes the
finite results from the theorem for arbitrary side length.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrll@{}}
\toprule
Side & Gates & Emitters & Attaining circuit & Lower bound credited by QArena\\
\midrule
4  & 7   & 4 & \href{\QA/s/48}{Aurora \#48}  & Gray Area Labs and Souvage\\
6  & 17  & 6 & \href{\QA/s/50}{Aurora \#50}  & Souvage\\
8  & 31  & 8 & \href{\QA/s/52}{Aurora \#52}  & Souvage\\
12 & 71  &12 & \href{\QA/s/87}{yicheng \#87}& Souvage\\
16 & 127 &16 & \href{\QA/s/88}{yicheng \#88}& Souvage\\
\bottomrule
\end{tabular}
\caption{Five finite optima in the QArena emitter model
\cite{qa,archive}. The two lower bounds for side four were independent.
The audit for sides 12 and 16 concerns those instances only.
The claim for all even sides is proved separately here.}\label{records}
\end{table}

\paragraph{Proof strategy.}
Fix a branch and split each paid gate into two trivalent tensors joined
by one bond. If $P$ emitter lifetimes are connected to the photons,
a spanning tree uses $P-1$ bonds to connect those lifetimes. Each
remaining bond contributes one independent cycle. We will prove that $P\ge L$ and that
the cycle count $c$ is at least
\[
             J=L^2/2-L.
\]
For example, on a $6\times6$ grid at least five gates connect the
lifetimes and at least twelve more create cycles.

The main obstruction is the scarcity of stabilizers of weight at most
four. In Sections~\ref{network}--\ref{counting} we derive a lower bound
on their weighted number from the cycle count. Regions where a single
bond carries two independent Pauli coordinates need a separate
argument. The lattice lemma in Section~\ref{lattice} supplies precisely
the missing terms. Section~\ref{finite} proves that the finite check in
that lemma covers arbitrary side length.

\section{An attaining circuit}\label{upper}

We use the alternating construction of \cite{qian,qa,archive}. Number rows and
columns from zero. Initialize one emitter in $\ket+$ per row. At each
column emit once from every row. Across the transition from column $j$
to column $j+1$, pair rows $i,i+1$ for every $i\equiv j\bmod 2$.
Apply $H$ on unpaired emitters. On a pair apply $H$ to both, then one
$\CZ$, then $H$ to both again. Interchange their row labels for future
operations. This last step is classical bookkeeping.

To verify the circuit let $a,b$ be the old bits and $c,d$ the next bits
in row order. Because the labels are exchanged, the transition amplitude is
\begin{align*}
 \langle d,c|H^{\otimes 2}\CZ H^{\otimes 2}|a,b\rangle
 &=\tfrac14\sum_{u,v\in\F}(-1)^{au+bv+uv+du+cv}\\
 &=\tfrac12(-1)^{ab+ac+bd+cd}.
\end{align*}
The phase supplies the four edges of a square face. The unmatched
rows acquire only a horizontal edge. Every interior vertical edge
occurs exactly once. At the two ends, supply the uncovered vertical
edges by direct $\CZ$ gates just before the corresponding emissions.
Measure the emitters in $X$ after the last column, correcting each
negative outcome by $Z$ on its last photon. The bit strings now have equal
amplitude magnitudes and exactly the phases of $G_L$.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(358,131)
\put(0,0){\gridexample}
\put(158,101){\color{ink}\rule{11pt}{5pt}}
\put(178,100){\small Paired across a transition}
\put(158,81){\color{copper}\rule{11pt}{2pt}}
\put(178,79){\small Paid separately at an end}
\put(158,49){\small $3+2+3+2+3=13$ pairs}
\put(158,31){\small $2+2=4$ end gates}
\put(158,10){\small\bfseries 17 gates for 36 photons}
\end{picture}
\caption{A $6\times6$ example. Each horizontal bar joins two vertical
edges supplied by one gate. The dots are photons.}\label{schematic}
\end{figure}

For $L=2h$ there are $h^2+(h-1)^2$ matched pairs and $2(h-1)$
end gates. The sum is $2h^2-1$. This proves the upper bound with a
fixed schedule.

\section{The network of a successful branch}\label{network}

\subsection{Lifetimes and cuts}
Fix a successful record. Fixing all outcomes also fixes the pair choices,
emitter assignments, photon order and classical corrections. We use
unnormalized maps throughout. If a success flag combines several
records, purity of its corrected photon state forces each nonzero
summand to have the same photon state. We may refine discarded qubits
by computational-basis measurements. Project any remaining emitters
onto a product basis vector of nonzero amplitude. The photon vector is
still a nonzero multiple of the target.

A lifetime is the part of an emitter wire from preparation to
destructive measurement or final projection. A reset starts a new
lifetime. A one-qubit Pauli measurement with the post-measurement
qubit retained can be split at its rank-one projector. Its two factors
are a measurement and a preparation. In particular no quantum bond
is supplied by a classical record.

The tensor of an emission is the copy tensor
$\ket{000}+\ket{111}$, with one input index read as a leg. A $\CZ$
is two copy tensors joined by a Hadamard bond, up to scalar, since its
diagonal is $(-1)^{ab}$. Local Hadamards give the same description for
a $\CX$. We absorb every intervening one-qubit Clifford on a leg.
Preparations and fixed measurement results give unary stabilizer tensors.

For a partition of the output sites let $\rho$ be the binary rank of
the adjacency matrix across the cut. The Schmidt rank is $2^\rho$
\cite{hein}. Indeed, after removing the within-side phases, the rows
are characters of the other side and precisely $2^\rho$ distinct
orthogonal characters occur. Since the grid is connected, all photons
belong to a single tensor-network component. Before adding the paid
bonds that component consists of $P$ lifetime paths with attached leaves.
If it uses $g'$ of the $g$ paid gates, its cycle rank is
\begin{equation}
              c=g'-P+1,\qquad g\ge c+P-1.                \label{cycles}
\end{equation}
Parallel edges count separately. Cutting immediately after any emission
prefix separates those photons from the rest through at most the live
emitter wires in the component. A binary bond can contribute at most a
factor of two to Schmidt rank. The cut rank therefore bounds both the
number of live emitters at this instant and $P$ from below.

\subsection{An order-independent prefix bound}
The distinction between linear and arbitrary decomposition trees
matters here. The ordinary rank-width of this grid is $L-1$
\cite{jelinek}. We need a prefix of rank $L$.

\begin{lemma}\label{prefix}
Every ordering of the sites of an $L\times L$ grid, $L\ge3$, has a
prefix of cut rank at least $L$.
\end{lemma}
\begin{proof}
Color the prefix red and its complement blue. If one row is blue
and every column is mixed, choose in each column a red site nearest
that row and the blue site one step closer. These matched pairs
form a triangular submatrix with ones on the diagonal. A selected
blue site can only see an off-diagonal red pivot at a strictly
smaller distance from the row. Hence at rank below $L$, any
monochromatic line forces a perpendicular monochromatic line of the
same color, by symmetry.

Suppose all lines are mixed, the rank is below $L$ and a row $A$ has
just one red site $v$, in column $B$. We claim that $B$ also has just
one red site. Use the same nearest-site pairs in the other $L-1$
columns. They exhaust the rank. Each column next to $B$ must have
a red pivot at distance one. Otherwise its blue site on $A$ sees $v$
and no selected red pivot, increasing the rank. The blue pivots in
those adjacent columns now lie on $A$. Any red site of $B$ other
than $v$ sees none of the blue pivots, so it has no blue neighbor.
Indeed its column in the crossing matrix vanishes on a full row basis.

If another red site exists in $B$, one side of $v$ along $B$ is
entirely red and the other entirely blue, both nonempty. Choose the
adjacent red pivots on the red side, possible because the first red
site next to $v$ has no blue neighbor. The blue site immediately
opposite in $B$ now sees $v$ but none of the chosen red pivots.
This contradicts the rank bound and proves the claim.

If all prefix ranks were below $L$, take the last prefix with a blue
row or column. There is one of each, and exactly one of each since
the next emission must destroy both. After it, all lines are mixed
and the two formerly blue lines share a unique red site. Until either
is hit again, all lines remain mixed since these lines meet every
perpendicular line in blue except at their intersection. At that next
hit the changed line has two red sites and remains mixed. A new
all-red perpendicular line would force an all-red parallel line,
which is impossible. The unchanged line now violates the claim.
\end{proof}

\section{A bound from short stabilizers}\label{weight}

Ignore Pauli phases and view stabilizers as a binary vector space.
For an independent family $\mathcal S$ of nonidentity stabilizers of
weight at most four, assign weight $5-\wt(s)$ to each $s\in\mathcal S$.
Let $W$ be the maximum sum over all such families. Single-site
Cliffords preserve $W$.

\begin{lemma}\label{small}
For even $L\ge4$ there is no stabilizer of weight one or two, and
$W=4L+4$.
\end{lemma}
\begin{proof}
Every stabilizer is a unique product of generators with a set $S$ of
centers. Its weight is $|S|$ plus the number of sites outside $S$ with
an odd number of neighbors in $S$. A singleton has weight three at
a corner, four elsewhere on the perimeter and five inside.
Two adjacent centers have weight equal to their degree sum, at least
five. For nonadjacent centers subtract twice the number of common
neighbors from that sum and add two. Weight at most four then requires
two common neighbors and degree sum at most six. Such a pair is
diagonally opposite in a corner face and has weight four.

Two observations handle larger $S$. Each side of the square missed
by the bounding box of $S$ contributes an exterior odd site just
outside the corresponding side of that box. These contributions are
distinct. Two or more consecutive empty rows between occupied rows
also give at least two exterior odd sites, one on each adjacent empty
row. The same holds for columns.

If $|S|=3$ and the weight is at most four, the box spans the whole
square along at least one axis, with no consecutive interior empty
lines. Thus $L\le 2\cdot3-1$ and $L=4$. Weight three would force both
axes to span the square, with three occupied lines on each. Across the
empty interior row the two neighboring rows must have identical
center sets in their column coordinates, since every site of the
empty row has even parity. This repeats a column, which is impossible.
If $|S|=4$ and the weight is four, both axes must span and $L\le7$.
For $L=6$ both axes need four occupied lines. Again an empty interior
row forces a repeated column. At $L=4$ every site is on the perimeter
or one diagonal step in from a corner.

Thus all short words use only $4L-4$ perimeter centers and four inward
diagonal centers. Their rank is at most $4L$, and only the four corner
generators have weight three. All perimeter generators together with the
four products of a corner and its inward diagonal neighbor attain the bound.
\end{proof}

Put $N=L^2$. Suppose, towards a contradiction, that $c<J$. We will show
\begin{equation}
                  W\ge 2N+4-4c.                          \label{mainineq}
\end{equation}
Together with Lemma~\ref{small}, this gives $c\ge N/2-L=J$.
A cycle can thus account for at most four units in the discrepancy
between the short words the network would supply and those available
on the grid.

\section{From a Clifford network to binary constraints}\label{binary}

Color the grid like a checkerboard, with the top left black, and let
$A$ denote adjacency from black to white. Apply $H$ at the white sites.
Summing the graph-state phases over the old white bits gives a uniform
superposition on the binary code
\[
     \code=\operatorname{row}[I\ A], \qquad
     \code^\perp=\operatorname{row}[A^{\mathsf T}\ I].
\]
These spaces specify the pure $X$ and pure $Z$ stabilizers, respectively.
Call the columns of the two displayed matrices $f_v$ and $h_v$,
in the same site order. We will represent $\code$ by local binary
linear spaces with one bit on each bond. The cost of passing from
Paulis to bits is controlled by cycles.

\subsection{Two independent Pauli coordinates}

Regard the tensors before contraction as stabilizer states on their
legs, with matching legs contracted by Bell bras. A transpose of a
Clifford can be absorbed at the other end of a bond. There is a
linear lift of every pure $X$ word of the output to local tensor
stabilizers that agree on both ends of each bond. To see this, let
$D$ be the product stabilizer space of the tensors on $n$ legs and
$B$ the span of the Bell checks on contracted pairs. After the
nonzero projection the stabilizer space, with Bell pairs retained, is
\[
                         (D\cap B^\perp)+B .
\]
Here orthogonality is symplectic. The indicated vectors stabilize the
projection up to sign. Their span has dimension $n$, because
$D=D^\perp$ and the pairing of $D$ with $B$ has rank
$\dim B-\dim(D\cap B)$. An output stabilizer extended by identity
therefore differs from a member of $D$ by Bell checks. Choose a lift
on a basis and extend linearly.

On a leg write the two Pauli coordinates as linear functions $a,b$
of the coefficient vector in this basis, identifying each function
with a column. The matrix
\[
                      M=ab^{\mathsf T}+ba^{\mathsf T}
\]
records the commutator on that leg. It is unchanged by single-qubit
Cliffords. The matrices agree across a bond, vanish on terminal and
unary legs, and sum to zero around each tensor. Call an edge
\emph{double} if its two functions are independent. Its matrix then
has rank two and image $\spn\{a,b\}$. All other matrices vanish.

\begin{lemma}\label{double}
In a connected component of double edges, let $z$ be the cycle
rank. Then $z\ge1$. The scalar functions exposed by the component
span at most $z+1$ dimensions.
\end{lemma}
\begin{proof}
Conservation excludes degree one, so there is a cycle. The $z$ chords
of a spanning tree span all the edge matrices by conservation across
each fundamental cut. At a copy tensor the three Pauli coordinates
in local bases have the form
\[
                      (a,b),\quad(a,d),\quad(a,b+d).
\]
This follows from equal flip bits and even diagonal parity. Adjacent
double edges thus share the nonzero vector $a$ in their images.
Order the edges by connected growth. The first image supplies two
dimensions. Each further matrix independent of the preceding ones
adds at most one dimension. A dependent matrix adds none, as its
image lies in the sum of the preceding images. The total is at most
$2+(z-1)$. At an exposed leg the diagonal function is zero or $a$,
so its single nonzero coordinate function is precisely $a$ in a
suitable basis.
\end{proof}

\subsection{Exact gluing and the cycle budget}

Fix each zero-image leg to identity and delete it. Encode the two
possible Paulis on a one-dimensional leg by a bit with zero for
identity. At each remaining ordinary tensor take the joint image
of the lifted stabilizers on its legs. At a double component take
the joint image on all its exposed legs. The resulting constraints
produce exactly $\code$. One inclusion follows from the chosen lift.
For the reverse inclusion, lift each local tuple inside its own
region. On the boundary the scalar value determines the Pauli, so
the choices match. Contracting gives a pure $X$ stabilizer of the
output, hence a word of $\code$. This argument requires the joint
image at each region. Taking separate images leg by leg would lose
constraints.

An ordinary trivalent tensor with nonzero flip function is now
three-bit equality. When the flip function is zero, three active legs
give even parity, since their nonzero diagonal functions sum to zero
and have rank two. Two active legs give equality. Unary tensors pin
a bit to zero or leave it free. Summing the indicators of these
spaces over internal bits gives the uniform state on $\code$ up to
a scalar, since each nonempty fiber has the same cardinality.

For a double component of cycle rank one or two,
Lemma~\ref{double} bounds the local code dimension by two or three.
Such a code has an explicit realization using equalities and ternary
parity constraints. For dimension one, copy the unique nonzero form.
For dimension two, form the pair sum once. For dimension three,
form all three pair sums and the triple sum from a pair sum and the
remaining input. Copy requested forms to their outputs and sum over
unused outputs. In the last case the incidence graph has seven
variable vertices, four parity vertices and twelve edges, hence two
cycles. The first two cases are trees. High-valence copies split into
trivalent trees. A zero-dimensional code needs only pins.

Keep each larger component as a \emph{special vertex} $i$, charged
its original cycle rank $z_i\ge3$. If $c'$ denotes the cycle rank
after these operations, then
\begin{equation}
                   c'+\sum_i z_i \le c.                    \label{budget}
\end{equation}
Contracting a connected region subtracts its internal cycle rank.
Replacing a small region adds back at most that amount. Deleting
edges, splitting product factors and suppressing equality wires
cannot raise total cycle rank, counted over all components.

\subsection{Removing assignments invisible on the photons}\label{hidden}

For a local linear space $C$ use its pure $X$ words in $C$ and its
pure $Z$ words in $C^\perp$. A consistent assignment agrees at the
two ends of every internal bond. We may require that restriction to
the photons be injective on consistent stabilizer assignments.

Indeed a nonzero assignment restricting to identity contains a
nonzero invisible pure $X$ or pure $Z$ part. In the $X$ case, choose
a bond carrying one in this assignment. Pin both ends independently
to zero and remove that bond. Adding the invisible word to any old
solution with a one there gives an equivalent solution with zeros,
without changing any photon. Conversely the pinned solutions satisfy
the old match. In the $Z$ case the sum of the chosen local dual
equations is the sum of the matching equations on the selected
bonds, with no photon terms. Any one such match follows from the
others. Delete it and project away its two ends.

Both operations preserve the set of output strings, including when
the bond is a loop. Restricting or projecting a special code cannot
increase its dimension. At an ordinary equality, pinning a leg pins
the others, while summing out a leg leaves equality. At even parity,
pinning leaves equality and summing removes the constraint. Propagate
these simplifications and discard photonless components. The grid's
cut ranks exclude any factorization separating photons. Each deletion
reduces the number of bonds and preserves \eqref{budget}, so this
process terminates. All remaining ordinary vertices are trivalent.
Independent consistent assignments now produce independent
stabilizers on the photons.

\section{Counting independent short words}\label{counting}

Change to copy coordinates at each ordinary vertex. For an even
parity tensor this amounts to applying $H$ to all three legs.
On any ordinary bond the local axes now either agree or exchange
$X$ and $Z$. We call the two cases straight and crossed. The three
flip bits at a copy agree and the three diagonal bits sum to zero.
Two photon legs on one ordinary vertex would give a weight-two
diagonal stabilizer, contrary to Lemma~\ref{small}.

Call an ordinary vertex with one photon a \emph{carrier} and one with
none a \emph{junction}. Let their numbers be $M$ and $b$. Special
vertex $i$ has $t_i$ photons on a set $T_i$ and $\ell_i$ other
incidences. A loop counts twice. Put $\ell=\sum_i\ell_i$ and let $k$
be the number of special vertices. Counting the internal degrees in
the connected graph gives
\begin{equation}
       M+\sum_i t_i=N,\qquad b+\ell+2=2c'+2k .             \label{degree}
\end{equation}

\subsection{Local choices at junctions}\label{groups}

Temporarily remove the carriers and special vertices. A group consists
of one connected component of the junctions with its dangling ends.
A direct bond between two removed vertices counts as a group with
two ends and no junction. Write $m$ for the number of ends facing
carriers, called ports, $l$ for the number facing special vertices,
$h$ for its junctions and $a$ for its internal cycle rank. Then
\begin{equation}
             h=m+l-2+2a,\qquad \sum m=2M,\quad\sum h=b .   \label{groupcounts}
\end{equation}
At a carrier the two port flip bits must agree. They specify the
photon flip, and the two diagonal bits specify its diagonal bit by
addition.

Initially require identity on every special end. Measure port weight
by the number of nonidentity ports, using the coordinates at the
carriers. A nonzero group assignment diagonal on all ports cannot
have port weight at most two. With identity elsewhere it would give
a forbidden short stabilizer or an invisible assignment.

We record the following choices, each of which can be declined.
\begin{itemize}
\item A \emph{cheap} port admits an assignment of weight at most
three flipping just that port. Call it an \emph{offer} if the weight
is at most two. Let $A_0$ count designated offers.
\item Partition the remaining noncheap ports into $B_0$ blocks.
Every pair in a block must admit an assignment supported on that
pair and flipping both. Singletons are allowed.
\item Choose independent diagonal assignments of weight three or four.
Write $s$ for the sum of five minus their port weights.
\end{itemize}
Write $D=m+A_0-B_0+s$. An unused singleton contributes zero to $D$.
Choices on disjoint pieces add when joining bonds are held at identity.

\begin{lemma}\label{tree}
Each group admits choices satisfying
\[
              A_0-B_0+s\ \ge\ m-2h-l
\]
except that a direct carrier-to-special bond can be short by one.
\end{lemma}
\begin{proof}
For $l=0$ it suffices to show $D\ge4-4a$. If $a\ge1$ leave
every port unused. A direct carrier-to-carrier bond cannot be
straight because of the diagonal-pair obstruction. A crossed one
gives two offers, so $D=4$.

For a tree of junctions, fuse straight internal edges as convenient.
The resulting copy has equal flips and even diagonal parity, and
its assignments extend across the fused edge. A straight port carries
junction $Z$ to carrier $Z$, and a crossed one takes it to $X$.
A copy cannot have two straight ports, which would give a forbidden
pair. With $u$ crossed ports one block of $Z$-pair links gives
$u-1$ units if $u\ge1$. With one straight port, pairing it in turn
with each crossed port gives $u$ offers and at least $2u$ units.

Call a terminal junction with two ports a cherry. With its stem
held at identity, two crossed ports give at least one unit, and a
straight and a crossed port give at least two. In the first case
we can also use $X$ on all three legs. This is diagonal at both
ports and puts $Z$ across a crossed stem. We use this assignment
in the following small trees.

\begin{itemize}
\item An end branch consisting of a cherry and the next junction with
one more port contributes at least two with its outgoing edge held at
identity. Only the two-crossed cherry needs attention. Fuse a straight
internal edge. Across a crossed edge, extend the cherry's $X$ assignment
by $Z$ on the new port. If that port is straight, this yields a
weight-three diagonal word. Otherwise the new port is cheap.
\item A whole three-port tree has two offers if a port is straight.
If all ports are crossed, use one block and the weight-three diagonal
word $XXX$.
\item In a four-port tree with a straight central bond, fuse the copies.
Four crossed ports give three units from the block and one from $XXXX$.
With a straight port the offers suffice. For a crossed central bond,
two cherries containing straight ports already suffice. If exactly one
has a straight port, extend the other cherry's $X$ assignment to that
port for a weight-three diagonal word. If neither does, every port
is cheap by extending the opposite cherry's assignment.
\item A five-port tree is a path of three junctions. If either cherry
has a straight port, combine it with the disjoint three-port end branch.
Otherwise, two straight internal edges allow fusion. With one straight
edge, fuse that side. Its three ports give either two offers or three
cheap ports using the opposite cherry, which still gives one unit.
With two crossed edges the separate cherry blocks give two units.
A straight middle port yields a diagonal triple by extending one cherry.
A crossed middle port is cheap, and using both cherries with identity
at the middle port gives a diagonal quadruple.
\item For three cherries at a central junction their three separate
scores suffice if any contains a straight port. Otherwise two straight
stems allow fusion of at least four crossed ports. With two crossed
stems, the two $X$ assignments meet as a $Z$ pair at the center,
adding a diagonal quadruple to the three blocks.
\end{itemize}
For at least six ports, four cherries suffice. With two cherries the
junction tree is a path and has two disjoint three-port end branches.
With three cherries there is only one branching junction. Either
one arm contains a three-port end branch, leaving two cherries, or
the last case above applies.

For $l\ge1$, the unused choice gives $A_0-B_0+s=-m$, which exceeds
$m-2h-2l$ by $4(l+a-1)$ by \eqref{groupcounts}. This is at least $l$
unless $l=1$ and $a=0$. Root a nonempty such tree at the special
end. A deepest junction supplies a cherry and the missing unit.
The only exception is the indicated direct bond, for which the
carrier port is left in its own singleton block.
\end{proof}

\subsection{The special interfaces}\label{special}

For a set $T$ of $t$ photon sites put
\[
 r=\rk f(T),\qquad
 \rho=r+\rk h(T)-t.
\]
Here and below the rank of a column family is over $\F$.
The second quantity is the cut rank of $T$. Indeed the black unit
columns in $T$ eliminate their rows from the white columns there,
leaving one off-diagonal block of the crossing adjacency. The other
family supplies the other block.

Let $\mu(T)$ count the maximum total short-word weight, with credit
$5-\wt$, obtained from pure $X$ and pure $Z$ stabilizers supported on
$T$. In each family take a basis of the span of words of weight three
using those words, then extend it with words of weight four. Equivalently, add the ranks of the words of weight at
most three and at most four in each family. These words are the short
dependencies among the $h$ and $f$ columns respectively. In particular,
$\mu$ is monotone under inclusion.

Inside $\spn f(T)$ call a vector \emph{near} if it is zero, a column
of $T$, or a sum of two such columns. Let $q$ be the rank of all
vectors outside this set.

\begin{lemma}[Lattice lemma]\label{pressure}
Let $z$ be an integer with $3\le z<J$ and $r\le z+1$. If
\[
                      p=2t-4z+4-\mu(T)>0,
\]
then $r=z+1$, $\rho=r$ and $p\le r-q$.
\end{lemma}

We prove this lemma in Sections~\ref{lattice} and~\ref{finite}.
Consider now a special vertex $i$ and omit its subscript. Its
local code has dimension at most $z+1$ by Lemma~\ref{double}.
Its restriction to $T$ contains the projection of $\code$, so
$r\le z+1$. By \eqref{budget}, $3\le z\le c<J$ under our contradiction
assumption. When $p\le0$, the words supported on $T$ alone suffice.
When $p>0$, Lemma~\ref{pressure} forces equality throughout.
Consequently the terminal projection is precisely the projection of
$\code$ and the terminal columns span the local rank-$r$ space.
We may identify those columns with $f(T)$, since they have the same
linear relations.

Let $D_0$ be the family of nonterminal columns in this identification.
Local words zero on $D_0$ extend by zero on the rest of the network.
They give $r-\rk D_0$ independent words of $\code$ supported on $T$.
The dimension of all such words is $t-\rk h(T)=r-\rho=0$. Thus
$D_0$ spans the full space. Since the far columns span at most $q$
dimensions, at least $r-q$ distinct incidences have near columns.

Each of these incidences already has a unit in Lemma~\ref{tree},
unless it connects directly to a carrier. In that case the near
representation gives a local $Z$ word on this bond and at most two
terminal sites. If it flips the carrier port in copy coordinates,
declare the port cheap, removing its singleton penalty. Its two
possible extra sites count toward the weight as usual. If it is
diagonal there, extend to the carrier photon, obtaining a word of
weight at most three. Count only one unit of this word. Distinct
direct-bond words use distinct interface incidences. Make all these
choices before combining the offers.

\subsection{Combining the counts}\label{combine}

An offer facing a cheap port on the same carrier combines with
that port's single-flip assignment. The result flips just one carrier
photon and acts on at most three other sites. With two offers there
are at most two other sites. Thus it earns at least one unit per offer.

Consider the remaining offers opposite one noncheap block. If there
are $u>0$ of them, choose one as an anchor. Pair it with each of
the other $u-1$ offers, completing the assignment with the two-port
link in the block. Each resulting word flips two carrier photons
and acts on at most two other sites. It earns at least one unit.
Each nonanchor photon appears in just its own flip pair. Together
with the earlier distinct singleton flips these patterns are
independent. The rule works even when both sides belong to one
group, because assignments add linearly. It loses at most one unit
per noncheap block. A port weight bounds the number of affected
carrier photons from above, since two ports can meet one photon.

For clarity, the earlier diagonal assignments are independent on
their disjoint groups. Direct diagonal bonuses use distinct special
bonds. At a vertex with $p>0$, all pure $Z$ words supported on $T$
are local assignments with zero interface because the terminal
relations agree. These three kinds of assignments are independent
before restriction and stay so by Section~\ref{hidden}. The flip
patterns separate the words formed from offers. All these assignments
act on the special terminals only by $Z$ at vertices with $p>0$ and
by identity elsewhere. Thus adding the selected pure $X$ words on
those terminals, and both pure families at vertices with $p\le0$,
preserves independence.

To keep track of each incidence, let $e_i$ count direct bonds
from special vertex $i$ to carriers. Let $n_i$ be the number of
these used for near-column bonuses, zero when $p_i\le0$.
By Lemma~\ref{tree}, before those bonuses the sum of the group
bounds is at least
\[
              2M-2b-2\ell + \sum_i(\ell_i-e_i).
\]
Each direct bonus adds one by removing a singleton penalty or
providing a diagonal word. For $p_i>0$ the count
$\ell_i-e_i+n_i$ covers at least the $r_i-q_i$ guaranteed near
incidences. Consequently
$\mu(T_i)+\ell_i-e_i+n_i\ge2t_i-4z_i+4$ in both cases.
Adding contributions gives
\begin{align*}
 W&\ge 2M-2b-2\ell+\sum_i(2t_i-4z_i+4)\\
  &=2N+4-4c'-4\sum_i z_i\\
  &\ge 2N+4-4c
\end{align*}
by \eqref{degree} and \eqref{budget}. This proves \eqref{mainineq}
subject to the lattice lemma. In particular, once the lemma is
established, \eqref{cycles} and Lemma~\ref{prefix} imply
$g\ge J+L-1$. At equality the photon component has exactly $L$
lifetimes. All of them are live together at a maximum-rank prefix
and there are no paid gates outside the component.

\section{The lattice lemma on a fixed square}\label{lattice}

In this section we reduce Lemma~\ref{pressure} to an enumeration of
small sets of columns. Section~\ref{finite} bounds the side length
needed for that enumeration. For a set $T$ put
\[
       d_f(T)=2\rk f(T)-|T|,\qquad d=d_f(T),\qquad
       U=V(G_L)\setminus T .
\]
Define $d_h$ in the same way. It suffices to test $z_0=\max(3,r-1)$
when $z_0<J$. The tests below show that $p\le2$ there, so increasing
$z$ even once removes all positive cases. Since $z\ge r-1$,
\[
                        p\le 8-2d-\mu(T).
\]
Thus only $d\le3$ matters. The space of words of $\code^\perp$
supported on $T$ has dimension $t-r$. Restricting $\code^\perp$ to
$U$ therefore gives rank $N/2-(t-r)$, so
\begin{equation}
         d_h(U)=d,\qquad |U|=N-2r+d\ge 2L+d.           \label{dual}
\end{equation}

\subsection{When every row and column meets both sides}

Suppose first that every line is mixed. Write $P,Q$ for the black and
white parts of $T$. Let $H_0$ be the rank of the submatrix of $A$
with rows outside $P$ and columns in $Q$. Then
$d=|P|-|Q|+2H_0$. Count white sites of $Q$ whose right neighbor exists
and lies outside $P$. The edges to those neighbors give a triangular
minor of the crossing block when ordered by column. Any other selected
white site adjacent to such a neighbor lies farther right than the
matched white site. Thus there are at most $H_0$ such edges. The
other three directions have the same bound.

For each row let $D$ be the number of runs of selected sites minus
the number of selected white ends. Summing the two horizontal
direction counts gives $2|Q|$ minus the number of selected white row
ends and the number of horizontal edges inside $T$. Adding
$|P|-|Q|$ thus gives the sum $D_h$ of the row costs. Consequently
$D_h\le d$, and likewise the column sum $D_v\le d$.
On a mixed line with $u$ changes of membership and $x,y$ selected
black and white ends, respectively, we have
$2D=u+x-y$. Each line has just one white end, so $D\ge0$.

Let $I$ be the sum of costs of the interior rows and columns, and
$O$ that of the outer two rows and outer two columns. Compare the
perimeter with the alternating pattern selecting precisely the white
sites. Each interior line has $1+x-y\le2D$ incorrect ends. Thus
there are $e\le2I$ incorrect noncorner perimeter sites. If there are
also $b_0$ incorrect corners, the number of changes around the rim
is at least $4L-4-2(e+b_0)$. Summed over the four boundary lines,
the end terms $x-y$ total $-4+2b_0$. Hence $O\ge2L-4-e$ and
\[
              2L\le2I+O+4\le2(D_h+D_v)+4\le16.
\]

This leaves sides $4,6,8$. The routine \texttt{mixed} enumerates the
nonconstant column masks with total vertical cost at most three.
After fixing the first and last masks, the horizontal budget for
changes is six minus the sum of the horizontal end terms.
Each row currently differing from its final bit requires at least
one further change. A still constant row agreeing with its final bit
requires at least two. We prune only on these necessary costs and
require every row to be mixed at completion. The test then uses the
actual ranks.

\subsection{When one side has an empty line}

Choose $V=T$ if this side has a blank row or column. We may also
choose $V=U$ if that side has a blank line, using $h$ there by
\eqref{dual}. A reflection of an even square interchanges colors,
so it suffices to describe one search with $f$. In the second case
we test the complement with the roles of $f$ and $h$ reversed.

Let $j$ be the dimension of the space of dependencies among the
columns on $V$. Let $S$ be the union of their supports. The columns
of $V\setminus S$ are independent modulo the span on $S$, and
\[
                 d_f(V)=|V|-2j,\qquad d_f(S)=|S|-2j.
\]
If $j=0$ then $|V|\le3$, too small for $p>0$ on the direct side
and impossible on the other by \eqref{dual}.

\begin{lemma}\label{peel}
For $j>0$ one can remove $m\ge2$ sites from $S$, obtaining a support
union $S'$ of nullity $j-1$ with $d_f(S')\le d_f(S)$. The removed
columns form a minimal dependency modulo $\spn f(S')$.
\end{lemma}
\begin{proof}
Take a blank row, transposing if needed. View the coefficients in a
dependency as linear functionals on the dependency space, zero off $S$.
At each black site its coefficient is the sum of the coefficients at
its white neighbors. Choose a white site $i$ of $S$ nearest the
blank row. One exists since the black columns are independent.
Let $u$ be the black neighbor one step toward that row.

If $u$ is short of the blank row, all its neighbors other than $i$
carry zero by the choice of $i$. Thus $i$ and $u$ carry the same
nonzero functional. If $u$ belongs to the blank row, its coefficient
and the two possible horizontal terms vanish. Hence $i$ agrees with
the site directly opposite it across the blank row. That site must
exist since the functional is nonzero.

Set the common functional to zero. The resulting codimension-one
subspace is the full dependency space on the union $S'$ of its
supports. At least the two indicated sites disappear. Therefore
$d_f(S')=d_f(S)+2-m\le d_f(S)$. Restrictions of the original
dependencies to the removed positions have dimension one, with the
unique nonzero restriction using every removed position. These are
exactly the dependencies in the quotient.
\end{proof}

\subsection{Enumerating in reverse}

Starting at the empty set, reverse Lemma~\ref{peel}. Every step
increases the nullity by one and never decreases $d_f$. All supports
retain a blank line. The first dependency has size at most five and
at least three by Lemma~\ref{small}, so $d_f\ge1$ from then on.
The next step may add only
\[
                      2\le m\le5-d_f(S)\le4
\]
positions. The following describes the complete search in
\texttt{anc/squares.py}.

\begin{enumerate}
\item In \texttt{start}, choose the white positions of a dependency
in increasing row-major order. Their neighbor sum determines the
black positions. Before choosing index $i$, the black coefficients
at indices below $i-L$ are final. If their weight plus the number of
chosen white sites is already five, no further choice is possible.
Run this also with exchanged colors to list all short words for $\mu$.

\item In \texttt{grow}, eliminate the existing columns from every
unused column. Retain all locations of each nonzero quotient vector.
A minimal pair consists of equal vectors. For three or four, the
vectors must be distinct and sum to zero. For a triple look up the sum
of the two smallest values. For a quadruple match the sum of the two
smallest with that of the two largest. All positions are considered,
regardless of distance. Discard duplicate unions, check the rank at
each step and omit unions with no blank line.

\item Restore $k=0,\dots,3-d_f(S)$ independent positions in all
possible ways, keeping a blank line. For independent additions the direct rank is $|S|+k-j$.
We may skip the direct test if that rank exceeds $J$ or if $\mu(S)$
already makes $p\le0$. The latter uses monotonicity. For the complement
require \eqref{dual}. In each remaining case compute the actual
$\mu(T)$ by elimination and evaluate $p$ at $z_0$. When positive,
check $r=z_0+1$, $p\le2$ and $\rho=r$, then enumerate the full span,
remove the near vectors and check $q\le r-p$.
\end{enumerate}

\section{Why side 32 suffices}\label{finite}

For the fifteen even sides $4$ through $32$ the enumeration just
described verifies the lattice lemma. On every nonempty support
retained in the recursion for $10\le L\le32$ it also verifies
\begin{equation}
   j\le 9,\qquad
   \max\{\text{occupied rows},\text{occupied columns}\}
                   \le 2d_f(S).                            \label{lines}
\end{equation}
These are checked conclusions. Neither bound is used to discard a
candidate on the tested squares.

\begin{lemma}\label{shrink}
Any configuration on an even square of side greater than 32 using at
most eight rows and at most eight columns can be placed on side 32
so that, in each column family $f$ and $h$, all columns at its sites
are unchanged up to relabeling the used coordinates.
\end{lemma}
\begin{proof}
The empty case is immediate. In one axis let $m\le8$ positions be
occupied. Keep the two margins, measured in empty positions, zero
if zero and otherwise shorten each to one or two with unchanged
parity. Preserve successive position differences one and two, and
shorten each larger difference to three or four with unchanged parity.
Counting one position plus both margins and all differences, the new
length is at most
\[
                 1+4(m-1)+4=4m+1\le33.
\]
It is even, hence at most 32. Each shortening removed an even number
of units. Restore these in pairs until the length is exactly 32.
There is enough to restore because the original length exceeds 32.

Apply this procedure on both axes. It preserves the color of each
site, its incidences with the boundary and all signed coordinate
differences of magnitude at most two. Larger differences stay larger.
Each coordinate in a column is the site itself or a unit step away.
The new arrangement therefore preserves exactly which coordinates
exist and which of them coincide, including coincidences involving
three or more columns. This gives the asserted relabelings.
\end{proof}

Suppose \eqref{lines} first fails along a reverse chain on a larger
square. Its first step uses at most five positions. At any later step
the preceding union $S'$ obeys \eqref{lines}, so the failing union
occupies at most
\[
                 2d_f(S')+5-d_f(S')\le8
\]
lines on each axis. Apply Lemma~\ref{shrink} to that entire union.
Every earlier set is a subset of it. All ranks, quotient dependencies
and occupied-line counts are preserved, and all sets still have blank
lines. The enumeration on side 32 would have encountered the same
failure. Thus \eqref{lines} holds on all larger squares.

After restoring independent columns, $|V|=2j+d_f(V)\le21$.
The complement case is excluded by \eqref{dual}. On the direct side
the restored set uses at most $2d_f(S)+3-d_f(S)\le6$ lines per axis.
Compress it and its entire chain together. Its rank
$j+d_f(V)\le12$ is below $J$ on side 32. Both column families,
hence $\mu,\rho$ and $q$, survive this compression. Any failure of
Lemma~\ref{pressure} would therefore have been detected on side 32.
This completes the lattice lemma and the proof of Theorem~\ref{main}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$t$ & $r$ & $p$ & $q$ & Positive tests\\
\midrule
5 & 4 & 1 & 3 & 293,686\\
5 & 4 & 2 & 0 & 3,504\\
6 & 4 & 1 & 0 & 100\\
6 & 4 & 2 & 2 & 1\\
7 & 5 & 1 & 4 & 1,036\\
\bottomrule
\end{tabular}
\caption{All positive tests at $z_0$ across the fifteen squares.
In every row $\rho=r$ and $p\le r-q$. Counts refer to tests.
When both sides have a blank line a set may be visited twice.}
\label{profiles}
\end{table}

For the two largest instances in Table~\ref{records}, the contradiction
in \eqref{mainineq} is especially short once the lattice lemma is known.
On side 12, $c\le59$ requires $W\ge56$ but $W=52$.
On side 16, $c\le111$ requires $W\ge72$ but $W=68$.
The checks at those two sizes need no compression.

\section{Which operations matter?}\label{clifford}

The upper bound uses only fixed pairings and measurements at the end.
The lower bound permits arbitrary classical control. Two further
changes of gate convention leave both minima unchanged.

\begin{corollary}\label{anygate}
Allow any two-qubit Clifford between emitters for one paid operation,
and any Clifford between the emitting qubit and its fresh photon at
emission. Theorem~\ref{main} still holds.
\end{corollary}
\begin{proof}
Up to single-qubit Cliffords and an exchange of output labels, any
two-qubit Clifford uses at most one $\CX$ (compare the gate classes
in \cite{barends}). Here is a direct argument. The Pauli images of
$X_1,Z_1$ anticommute on precisely one of the two outputs. Call that
output the first. On the other output the images commute, so their
binary span there has dimension at most one. By changing basis on
the first input make the second leg of the $Z_1$ image trivial.
Local output Cliffords, including Pauli sign changes, now put the
images into the form $XI,ZI$ or $XX,ZI$. In the latter case undo
one $\CX$ from the first to the second qubit. The remaining operator
commutes with the full first-qubit algebra, hence acts only on the
second qubit. Future emitter labels can track all exchanges because
connectivity is unrestricted.

At emission the tensor on the input, output emitter and photon is a
three-qubit stabilizer state up to normalization. Feed half a Bell
pair into the input to see this. If one leg factors, split it off.
The other two form a product or a Bell pair up to local Cliffords.
Otherwise there is a stabilizer supported on each pair of legs, since
projection from the three-dimensional stabilizer space to one leg has
a nonzero kernel. No one-leg stabilizer exists. The pair stabilizers
on legs $12$ and $23$ must agree in axis at leg 2. Normalize them to
$ZZI,IZZ$. A third independent generator must flip all three legs,
as an independent diagonal generator would give a single-site word
modulo the two pairs. Local phase gates and sign changes reduce it
to $XXX$. The tensor is therefore a copy in local bases.

The cut argument still applies before factoring any emissions.
Splitting product tensors and suppressing Bell wires leaves a network
of the type used in Section~\ref{binary} with no more cycles. The
short-word argument applies to that network. The original schedule
of Section~\ref{upper} remains available.
\end{proof}

The restrictions that remain are significant. For example, a photon
returning for another interaction would introduce a quantum wire
across an emission cut. The argument does not price such a wire.
It also does not determine the optimum for non-Clifford operations,
approximate preparation or minimum circuit depth.

\section*{Reproduction and scope of verification}

From the source directory run
\begin{quote}\small
\texttt{python -I -B anc/squares.py}\\
\texttt{cd anc}\\
\texttt{lean Compression.lean}
\end{quote}
The Python check uses Python 3.12 and its standard library. It visits
9,212 support unions with a blank line, tests 135,380 mixed masks and
checks the 298,327 positive cases in Table~\ref{profiles}. It uses
integer bit sets and exact binary elimination. Individual sides may
be given as arguments. The full run also compares the aggregate
counts with the displayed table.

The Lean file uses Lean 4.36.0 with its standard library.
It checks the arithmetic of shortening an axis and restoring the
required length, the margin and gap conditions, and supporting
bounds for the first failure, complement exclusion and final count.
The proof that coordinate coincidences preserve the column families
is written above. The tensor-network argument and the Python
enumeration are outside Lean. The earlier archive \cite{archive}
contains two further implementations of the lattice check and
replays of the circuits for sides 12 and 16.

\paragraph{Contributions and disclosure.}
Dylan Souvage directed this project. OpenAI Codex developed the
argument, wrote and ran the checks, prepared the Lean lemmas,
searched the literature and drafted the manuscript. Separate Codex
reviews examined the network and lattice arguments. Earlier work on
the grid problems included consultation with Gemini and Kiro Crew.
The circuit and proof credits for the benchmark instances are given
in Table~\ref{records}. No human mathematical review of this
manuscript is claimed.

\end{document}